\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[utf8]{inputenc}
\usepackage{amssymb,amsthm,amsmath}
\usepackage{tikz}
\usepackage{cleveref}
\usepackage[vlined,linesnumbered,ruled,resetcount]{algorithm2e}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newcommand{\kforests}{{\sc \(k\)-forests}}
\newcommand{\kforestdecomposition}{\textnormal{\scshape \(k\)-ForestDecomposition}}
\DeclareMathOperator{\csopt}{CS-OPT}
\newsavebox{\myproblembox}
\newenvironment{myproblem}[1]{%
    \par\addvspace{\medskipamount}%
    \begin{lrbox}{\myproblembox}%
    \begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}%
    \noindent#1.\enspace\itshape\ignorespaces
}{%
    \end{minipage}%
    \end{lrbox}%
    \noindent\fbox{\usebox{\myproblembox}}\par\addvspace{\medskipamount}%
}

\DeclareMathOperator*{\argmin}{arg\,min}

\newcommand{\calM}{\mathcal{M}}
\newcommand{\calG}{\mathcal{G}}
\newcommand{\calV}{\mathcal{V}}
\newcommand{\calE}{\mathcal{E}}

\def\myparagraph#1{\vspace{2pt}\noindent{\bf #1~~}}

\title{Minimum-weight $k$-forest packing by divide and conquer}
\author{
    Pavel Arkhipov \qquad Vladimir Kolmogorov\\[4pt]
    Institute of Science and Technology Austria\\
    \texttt{\{pavel.arkhipov,vnk\}@ista.ac.at}
}
\date{}

\begin{document}

\maketitle

\begin{abstract}
We consider the following \kforests\ problem: compute $k$-edge-disjoint forests of a given undirected weighted graph
that cover as many edges as possible, and have minimum total weight among all such packings.
We report a simple divide-and-conquer algorithm for this problem that runs in $O(m^{1+o(1)})$ time  plus the time for \kforestdecomposition, the problem of decomposing {\bf all} edges of a given graph into $k$ forests, assuming that such a decomposition exists.

A recent Hexagon submission by Terao~\cite{hexagon:2612.01707v1} gives an $O(m^{1+o(1)})$ algorithm for both problems.
Our approach can potentially simplify the method in~\cite{hexagon:2612.01707v1}.
\end{abstract}


\section{Introduction}\label{sec_intro}

This paper studies the following problems.
\begin{myproblem}{\underline\kforests}
    Given undirected weighted connected graph $G=(V,E,w)$ and integer $k\ge 1$,
    find $k$ edge-disjoint forests $F_1, \ldots, F_k \subseteq E$ with the maximum
    number of covered edges $|F_1 \sqcup \ldots \sqcup F_k|$. Moreover, the total edge weight $w(F_1) + \ldots + w(F_k)$ should be minimized.
\end{myproblem}

\begin{myproblem}{\underline\kforestdecomposition}
    Given undirected connected graph $G=(V,E)$ and integer $k\ge 1$,
    either find a decomposition of $G$ into $k$ edge-disjoint forests, or report that no such decomposition exists.
\end{myproblem}

Gabow and Westermann~\cite{gabow1992forests}
gave a $\widetilde O(m+kn^2)$-time algorithm. More recently,
Zhou~\cite{zhou2026arborescence} presented an algorithm with $\widetilde O(km^{1+o(1)}+k^5n)$ complexity.
For the unweighted version of problem (with $w=(0,\ldots,0)$), Arkhipov and Kolmogorov~\cite{arkhipov2024faster}
gave an algorithm running in
$O(km^{1+o(1)}+k^3\min\{kn,m\}\log^2 n)$ time.

A very recent Hexagon submission  by Terao~\cite[Theorem 3]{hexagon:2612.01707v1} gives an $O(m^{1+o(1)})$ algorithm for both problems.

In this paper we show the following result.
\begin{theorem}\label{th_main_theorem}
    There is a randomized Las Vegas algorithm for \kforests\ whose expected complexity is
    $
        O(m^{1+o(1)} + T_{dec})
    $, where $T_{dec}$ is the complexity of solving the \kforestdecomposition\ problem.
\end{theorem}

%

\section{Proof overview}\label{sec_overview}
Our method is based on the algorithm of Chandrasekaran and Sagar \cite{chandrasekaran2026canonical},
which for a given undirected graph $G=(V,E)$ (possibly with multiedges) and nonnegative rational parameter $\lambda$ computes
\begin{equation}\label{eq:partitions-opt}
\Pi\in\argmin_\Pi \Phi_{G,\lambda}(\Pi),\qquad\quad \Phi_{G,\lambda}(\Pi) := |\delta_G \Pi|-\lambda(|\Pi|-1)
\end{equation}
Here $\Pi$ is a partition of $V$, and $\delta_G\Pi$ is the set of edges $e\in E$ whose endpoints are in different components of $\Pi$.

\begin{theorem}[{\cite[Theorem 1.2]{chandrasekaran2026canonical}}]\label{th:SC}
There is a randomized Monte-Carlo algorithm that takes multigraph $G=(V,E)$ with $n$ nodes and $m$ edges,
value $\lambda\ge 0$ and parameter $\eta\in(0,1)$, and solves optimization problem~\eqref{eq:partitions-opt} with probability at least $1-\eta$.
If $\lambda=p/q$ with $p,q\in\mathbb Z$ and $p,q,1/\eta$ are polynomially bounded in $N:=m+n$ then
it uses $O(\log (n/\eta))$ calls to maxflow problems on graphs with $O(N)$ nodes, $O(N\log^2 n)$ edges
and polynomially bounded capacities, and does $\tilde O(N)$ extra expected work.
In particular, its expected complexity is $O(N^{1+o(1)})$ if the almost linear time maxflow algorithm in~\cite{vandenbrand2023deterministic} is used.
\end{theorem}
The algorithm in \cite{chandrasekaran2026canonical} can also handle weighted graphs, but we will only need the unweighted version.
The call to the Chandrasekaran-Sagar optimization procedure will be denoted as $\csopt(G,\lambda)$.

Let $\calM_k(G)$ be the $k$-fold union of the graphic matroid of $G$.
Thus, subset $F\subseteq E$ is independent in $\calM_k(G)$ if it can be partitioned into $k$ edge-disjoint forests of $G$.
We will show the following results.
\begin{theorem}\label{th:max-base}
There exists an algorithm that computes a minimum-weight base of $\calM_k(G)$ for a weighted undirected graph $G=(V,E,w)$.
It calls $\csopt(\cdot,k)$ for connected graphs whose total number of edges is $O(m\log m)$, and does $O(m\log m)$ extra work.
It produces a correct output assuming that all calls $\csopt(\cdot,k)$ output correct answers.

In particular, it can be implemented in $O(m^{1+o(1)})$ expected time for connected graphs to produce a correct output with probability at least $1-n^{-1}$.
\end{theorem}

Once we have computed a candidate minimum-weight base $F\subseteq E$, we use
a \kforestdecomposition\ algorithm to partition $F$ into forests.
The resulting packing is optimal with probability at least $1-n^{-1}$.
The expected running time is $O(m^{1+o(1)}+T_{dec})$.
The next theorem gives an efficient procedure for verifying optimality of a candidate solution,
and concludes the proof of Theorem~\ref{th_main_theorem}:
we can repeatedly run the Monte-Carlo algorithm and then verify whether its output is optimal,
thus turning a Monte-Carlo algorithm into a Las-Vegas algorithm.

\begin{theorem}\label{th:certification}
There exists an algorithm that for a given weighted connected graph $G=(V,E,w)$ and edge-disjoint forests $F_1,\ldots,F_k$ of $G$
certifies whether $F=F_1\sqcup \ldots \sqcup F_k$ is an optimal solution of \kforests. Its complexity is $O(1+m\log(m+2))$ time and $O(1+m)$ space.
\end{theorem}

The next sections establish the basis-selection, decomposition, and certification bounds.

\section{Computing a minimum-weight base of $\calM_k(G)$}\label{sec_min_weight_base}
For a graph $G$ on nodes $V$ and partition $\Pi$ of $V$, let $G/\Pi$ be the graph obtained from $G$ by 
contracting each part to a vertex, deleting loops, and retaining parallel edges.
For a set of edges $F$ and subset $C\subseteq V$ we denote $G[C]$ to be the subgraph of $G$ induced by $C$,
and $F[C]$ to be the set of edges in $F$ whose endpoints belong to $C$.

The following theorem shows a connection between optimization problem~\eqref{eq:partitions-opt}
and the \kforests\ problem. It is stated in \cite[Lemma 6.1(3)]{chandrasekaran2026canonical}
(for the finest optimal partition). For completeness, we will repeat the proof.
\begin{theorem}[\cite{chandrasekaran2026canonical}]\label{th:partitions-and-kforests}
Consider optimal partition $\Pi\in\arg\min_\Pi \Phi_{G,k}(\Pi)$ for graph $G=(V,E)$ and parameter $\lambda=k$. \\
(a) For each part $A\in \Pi$, the induced graph $G[A]$ contains $k$ edge-disjoint spanning trees.  \\
(b) The edges of graph $G/\Pi$ can be partitioned into $k$ forests. \\
(c) Subset $F\subseteq E$ is a base of $\calM_k(G)$ if and only if $F\cap\delta_G \Pi=E\cap\delta_G\Pi$
and $F[C]$ is a base of $\calM_k(G[C])$ for each $C\in \Pi$. \\
(d) The singleton partition minimizes $\Phi_{G,k}$ if and only if $E$
can be partitioned into $k$ forests.
\end{theorem}
\begin{proof}
We use the following two criteria for a loopless multigraph $\calG=(\calV,\calE)$.
\begin{itemize}
    \item By the Tutte-Nash-Williams tree-packing theorem~\cite{tutte1961connected,nashwilliams1961trees}, $\calG$ contains
    $k$ edge-disjoint spanning trees if and only if every partition $\Lambda$
    of $\calV$ satisfies $|\delta_{\calG}\Lambda|\ge k(|\Lambda|-1)$.
    \item By Nash-Williams's forest decomposition theorem~\cite{nashwilliams1964forests}, $\calE$ can be
    partitioned into $k$ forests if and only if every nonempty
    $C\subseteq \calV$ satisfies $|\calE[C]|\le k(|C|-1)$.
\end{itemize}
\myparagraph{Part (a)}
Let $\Lambda$ be a partition of a part $A\in\Pi$.
Replacing $A$ by the parts of $\Lambda$ changes the objective by
$
    |\delta_{G[A]}\Lambda|-k(|\Lambda|-1)
$.
Optimality of $\Pi$ makes this difference nonnegative for every $\Lambda$.
The Tutte-Nash-Williams tree-packing theorem therefore gives $k$ edge-disjoint
spanning trees in $G[A]$.

\myparagraph{Part (b)}
Write $\overline G=G/\Pi$ and let $S$ be a nonempty subset of its vertices.
Merging the corresponding parts of $\Pi$ changes the objective by
$
    k(|S|-1)-|E(\overline G[S])|
$.
Optimality gives $|E(\overline G[S])|\le k(|S|-1)$ for every nonempty $S$.
By Nash-Williams's forest decomposition theorem, $E(\overline G)$ can be partitioned
into $k$ forests.

\myparagraph{Part (c)}
An independent set contains at most $k(|C|-1)$ edges inside each
part $C$ and at most $|\delta_G\Pi|$ crossing edges. If $F[C]$ is a base
for every $C$, then by (a) it has exactly $k(|C|-1)$ edges, so in any
decomposition of $F[C]$ into $k$ forests each forest is a spanning tree.
If $F$ also contains all crossing edges, combine these trees with the
quotient forests from (b), matching colors. Each resulting color is a
forest because its quotient is a forest. Thus $F$ is independent and
attains all the edge bounds, so it is a base.

Conversely, the trees from (a) together with the quotient forests from (b)
give an independent set attaining all the bounds. Every base therefore
attains each bound, so it contains every crossing edge and its restriction
to each part is a base there.

\myparagraph{Part (d)}
If the singleton partition is optimal, (b) gives the desired
decomposition. Conversely, if $E$ can be partitioned into $k$ forests,
forming a part $C$ from singletons removes at most $k(|C|-1)$ crossing
edges. Thus forming the parts of any partition cannot decrease the
objective below its singleton value.
\end{proof}

Theorem~\ref{th:partitions-and-kforests} motivates the following divide-and-conquer algorithm. 

\begin{algorithm}[!h]
    \DontPrintSemicolon
    \SetNoFillComment
    \KwIn{loopless multigraph $G=(V,E,w)$, independent set $F$ of $\calM_k(G)$}
    \KwOut{minimum-weight base of $\calM_k(G)$ containing $F$}
    split $E- F$ into its $\lceil |E-F|/2\rceil$ lightest edges $A$ and the rest $B$ \\
    call $\Pi=\csopt(G',k)$ for graph $G':=(V,F\cup A)$,    \\
    if $B=\varnothing$ then return $\begin{cases}
           F\cup A &\mbox{if }\Phi_{G',k}(\Pi)=\Phi_{G',k}(\{\{v\}:v\in V\}) \\
           F       &\mbox{otherwise}
           \end{cases}$
            \\
    let $\overline G=G/\Pi=(\Pi,\overline F\cup\overline A\cup\overline B)$ where $\overline X=X\cap\delta_G\Pi$ for $X\subseteq E$
   \\
    return
    $$
        F\ \cup\ {\tt MinWeightBase}(\overline G,\overline F\cup\overline A)
        \ \cup\ \bigcup_{C\in\Pi}
            {\tt MinWeightBase}(G'[C],F[C]) 
    $$
    \caption{$\texttt{MinWeightBase}(G,F)$}
    \label{proc_augment_single_cs}
\end{algorithm}

The next theorem establishes correctness and complexity of Algorithm~\ref{proc_augment_single_cs}.

\begin{theorem}\label{th:MinWeightBase-correctness}
If Algorithm~\ref{proc_augment_single_cs} terminates and all calls to $\csopt(\cdot)$ return minimizing partitions 
 then the output is correct, i.e.\ it is a minimum-weight base of $\calM_k(G)$ containing $F$.
\end{theorem}

\begin{proof}
We will prove the theorem assuming that all edge weights are unique. This will imply the general case since for every execution of the algorithm with weights $w$
there exist vector $w'$ with unique edge weights which is (i) consistent with $w$ (i.e. $w'_e<w'_f$ implies $w_e \le w_{f}$),
and (ii) yields the same output of the algorithm.\footnote{To find such $w'$, decrease weights $w_e$ for $e\in A$ by a sufficiently small constant whenever
the algorithm splits $E-F$ into $A$ and $B$ at line 1. When the algorithm terminates, add a sufficiently small perturbation to each edge weight to make them unique.}

We use induction on the depth of the recursion tree, which is finite by assumption. At a leaf node have $B=\varnothing$, and so $A$ has at most one edge.
By Theorem~\ref{th:partitions-and-kforests}(d), the singleton test
accepts exactly when $F\cup A$ is independent. Otherwise $F$ is already
a base.

Now consider a computation at a non-leaf node. 
Since $\calM_k(G)$ is a matroid,
its minimum-weight base can be found by a greedy algorithm
that starts with $F$, then goes through edges of $A\cup B$ in the order of increasing weights
and adds them to the current solution if remains independent in $\calM_k(G)$.
Let $F'$ be the result after processing edges in $A$; it is the minimum-weight base of $\calM_k(G')$ containing $F$.
Theorem~\ref{th:partitions-and-kforests}(c) implies that 
$
    F'=\overline F\ \cup\ \overline A
    \ \cup\ \bigcup_{C\in\Pi}F^\ast_C
$ where $F^\ast_C$ is the minimum-weight base of $\calM_k(G'[C])$ containing $F[C]$.
By the induction hypothesis, $F^\ast_C = {\tt MinWeightBase}(G'[C],F[C])$.
Next, we need to process edges of $B$. We know that each $C\in \Pi$ already contains $k$ spanning trees in $F'$.
This implies that edges in $B[C]$ will not be added to the solution,
and the greedy algorithm will not change if each $C\in\Pi$ is contracted to a vertex.
The process on the contracted graph outputs set $\overline F^\ast$, which is the minimum-weight base of $\calM_k(\overline G)$
containing $\overline F\cup \overline A$. By the induction hypothesis, 
$\overline F^\ast={\tt MinWeightBase}(\overline G,\overline F\cup\overline A)$.
We conclude that the greedy algorithm outputs the set returned at line 5 of the algorithm.
\end{proof}

\begin{theorem}\label{th:MinWeightBase-complexity}
Consider call $\texttt{MinWeightBase}(G,\varnothing)$ for a connected graph $G=(V,E,w)$. \\
(a) The maximum depth of recursion is $O(\log m)$. \\
(b) Calls $\csopt(\cdot,k)$ at a fixed depth are done for edge-disjoint graphs (and thus
their total number of edges is at most $m$). \\
(c) The algorithm can be implemented in $O(m^{1+o(1)})$ expected time to produce a correct output with probability at least $1-n^{-1}$.
\end{theorem}
\begin{proof}
\myparagraph{Part (a)}
If $|E|-|F|=|A|+|B|\le 1$ then
$B=\varnothing$ and the call returns without recursing. Otherwise,
for every recursive call $\texttt{MinWeightBase}(\tilde G,\tilde F)$ with $\tilde G=(\tilde V,\tilde E)$
we have either $\tilde E-\tilde F\subseteq A$ or $\tilde E-\tilde F\subseteq B$,
and so $|\tilde E|-|\tilde F| \le \lceil \tfrac {|E|-|F|}2 \rceil$ in each case. This establishes the first claim.

\myparagraph{Part (b)}
By construction, every edge of the input graph $G$ is present in at most one recursive call at line 5 of the algorithm.
Therefore, all calls to $\texttt{MinWeightBase}(\cdot)$ at a fixed depth are done for edge-disjoint graphs. 

\myparagraph{Part (c)}
Let us treat calls to $\csopt(\cdot)$ for graphs at a fixed level as a single call to $\csopt(\cdot)$ on the union of all these graphs.
The implementation $\csopt(\cdot)$ described in Theorem~\ref{th:SC} with parameter $\eta=m^{-c}$ (for any fixed constant $c>0$)
gives a $O(\log n)\cdot O(m^{1+o(1)})=O(m^{1+o(1)})$ expected runtime.
\end{proof}

\section{Certification algorithm}\label{sec_certification}

We first check that all proposed edge labels belong to $E$ and occur at most once, that every forest index is in $\{1,\ldots,k\}$, and that each indexed edge set is a forest. The acyclicity check is described below.
Write $F_i$ for the forest of index $i$ and $F = F_1 \sqcup \cdots \sqcup F_k$.
We represent a proposed packing by its edge labels and their forest indices, storing only nonempty forests.
Any uncovered loops can be discarded since they are loops of $\calM_k(G)$.

\subsection{An optimality criterion}\label{sec_weight_test}

For each uncovered edge $e \in E \setminus F$, put $F_{\le w(e)} = \{f \in F : w(f) \le w(e)\}$.
We claim that the packing is optimal if and only if
\begin{equation}\label{eq_weight_test}
 F_{\le w(e)} \cup \{e\} \text{ is dependent in } \calM_k(G)
 \qquad\text{for every } e \in E \setminus F.
\end{equation}
Indeed, suppose the set in \cref{eq_weight_test} is independent for some $e$.
Extend it to a basis of the restriction to $F \cup \{e\}$.
The basis has at least $|F|$ edges, since $F$ is independent.
If it has exactly $|F|$ edges, it replaces one edge of $F$ of weight strictly greater than $w(e)$ by $e$.
In either case we obtain a better packing.

Conversely, run the greedy algorithm in nondecreasing weight order, putting covered edges before uncovered edges of the same weight.
Under \cref{eq_weight_test}, greedy takes exactly the edges of $F$.
Indeed, each covered edge preserves independence, and when greedy considers an uncovered edge $e$, it has already taken all of $F_{\le w(e)}$.
Thus $F$ is a minimum-weight basis by the matroid greedy theorem.

By Nash-Williams's theorem~\cite{nashwilliams1964forests}, the test for $e = uv$ in \cref{eq_weight_test} holds precisely when some $X \subseteq V$ containing $u$ and $v$ satisfies
\begin{equation}\label{eq_tight_witness}
 |F_{\le w(e)}[X]| = k(|X| - 1).
\end{equation}
Indeed, adding $e$ can violate the forest inequalities only on a set containing both endpoints.
Each forest contributes at most $|X| - 1$ edges to the left-hand side.
Thus equality holds exactly when the edges of weight at most $w(e)$ inside $X$ form a spanning tree of $X$ in every $F_i$.

\subsection{Cyclic scanning}\label{sec_cyclic_scanning}

We use cyclic scanning as described by Gabow and Westermann~\cite[Lemma 2.2]{gabow1992forests}.
See also Zhou~\cite[Lemma B.1]{zhou2026arborescence} for the case of $k$ spanning trees.
We search the full forests $F_1,\ldots,F_k$ and reject as soon as a search from $e$ needs an edge heavier than $e$.
This lets us keep the forests fixed as the weight threshold increases.
We mark covered edges during the searches and keep all marks from one search to the next.
Initially no edge is marked.

Process the uncovered edges $e$ in nondecreasing order of weight.
For each $e$, start a queue with the pair $(e,1)$.
A pair $(x,i)$ asks us to find the path in $F_i$ between the endpoints of $x$.
Until the queue is empty, remove its first pair $(x,i)$ and proceed as follows.
\begin{enumerate}
\item If the endpoints of $x$ lie in different components of $F_i$, reject the packing.
\item Otherwise, for each unmarked edge $f$ of the path in $F_i$, reject if $w(f) > w(e)$.
If $w(f) \le w(e)$, mark $f$ and append $(f,i+1)$ to the queue, where the index after $k$ is $1$.
\end{enumerate}
If every search finishes without a rejection, accept the packing.

\paragraph{Correctness.}
Suppose first that \cref{eq_tight_witness} holds for the current edge $e$ and some set $X$ containing both endpoints.
Every pair of vertices in $X$ is joined in each $F_i$ by a path inside $X$ using only edges of weight at most $w(e)$.
This path is unique in the full forest $F_i$.
Starting from $(e,1)$, the search therefore stays inside $X$ and cannot reject.

Conversely, suppose the queue for $e$ becomes empty without a rejection.
For each $i$, let $H_i$ consist of all edges of $F_i$ marked so far, including in earlier searches.
For every $f \in H_i$, the search that marked $f$ also processed $(f,i+1)$.
Hence the endpoints of $f$ are connected in $H_{i+1}$.
Each component of $(V,H_i)$ is therefore contained in a component of $(V,H_{i+1})$.
Going once around the cycle of indices shows that all $k$ component partitions coincide.

The initial pair $(e,1)$ ensures that the endpoints of $e$ belong to a common component $X$ of $(V,H_1)$.
Each $H_i[X]$ is a spanning tree of $X$.
Since we processed the uncovered edges in nondecreasing weight order, every edge marked so far has weight at most $w(e)$.
This proves \cref{eq_tight_witness} for $X$.
In particular, we can contract each common component in every forest for all later searches.

\subsection{Implementation and running time}\label{sec_scan_time}

There are at most $m$ queue entries over all searches.
Each uncovered edge starts one search, and each covered edge enters a queue only when first marked.
It remains to show how to skip previously marked portions of paths without scanning them again.

\paragraph{Representing the forests.}
For each $f = uv \in F_i$, create records for $(u,i)$ and $(v,i)$.
Also create the two endpoint records for the forest in which each edge could be queried.
This forest is $F_1$ for an uncovered edge and $F_{i+1}$ for an edge of $F_i$.
There are at most $4m$ records before duplicates are removed.
Group equal records by two stable counting sorts and store pointers from each edge to the records it needs.
Since $G$ is connected, $|V|\le m+1$. For $k\le m$, both sorts take $O(m)$ time.
For $k>m$, first sort the occurring forest indices and replace them by consecutive indices for the purpose of grouping these records. This takes $O(m\log(m+2))$ time.
A vertex that occurs only in a query for a given forest is isolated in that forest.

On these records, a depth-first search checks acyclicity and roots every tree.
Store the original component, parent edge, and depth of every vertex in each forest in which it has a record.
In particular, the first step of a scan takes constant time.

\paragraph{Reporting unmarked edges.}
In each rooted forest, contract marked edges as soon as they are marked.
Represent a contracted component by its vertex nearest the root.
For a path query between $u$ and $v$ in a single tree, find the representatives of $u$ and $v$.
If they coincide, all edges on the path have been marked.
Otherwise choose the deeper representative $z$, breaking ties arbitrarily.
The parent edge of $z$ is unmarked and lies on the path.
Indeed, in the contracted tree the other component cannot be a descendant of the component of $z$.
Report the parent edge, contract it if the weight test passes, and repeat until the representatives coincide.

These are the static tree set union operations of Gabow and Tarjan, as used by Gabow and Westermann~\cite[Lemma 3.1]{gabow1992forests}.
The rooted trees are known in advance, and each contraction links a vertex to its parent.
A find operation returns the vertex closest to the root in the current component.
There are $O(m)$ finds and links, since each iteration either reports a new edge or ends a query.
The data structure takes $O(m)$ total time and space, including initialization.
Sorting the uncovered edges by weight takes $O(m\log(m+2))$ time and can be omitted for sorted input.
The total time is $O(m\log(m+2))$ for $m\ge 1$, and the space is $O(m)$. An empty graph is handled directly.

\paragraph{AI disclosure}
The proof ideas in this paper are AI-generated. GPT-6.2 Astra, GPT-6.2 Sol, and GPT-6.3 Astra were used. \Cref{sec_intro,sec_overview,sec_min_weight_base} are written by humans with the help of AI; \cref{sec_certification} is completely AI-generated.
Before \cite{hexagon:2612.01707v1}, the complexity for $T_{dec}$ came from known reductions (\cite{gholami2026constructive,deak2026asymptotically}) and was $O(k m \log m)$.

\bibliographystyle{alpha}
\bibliography{bibliography}

\end{document}